\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[A shape of maximal degree $135$ in the plane Jacobian problem]{A shape of maximal degree $135$ in the plane Jacobian problem:\\ exclusion of the complete chain $(9,36)$, $(9,24)$, $(11/3,8)$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{23 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, one shape is given
by the complete chain $(9,36)$, $(9,24)$, $(11/3,8)$ with $(m,n)=(2,3)$, that is, by standard
$(2,3)$-pairs of degrees $(90,135)$. We show that no such pair exists. The argument is short;
it does not itself use a computer search. The divisibility theorem of Guccione--Guccione--Valqui, applied
as these authors do for the chain $(8,32)$, $(8,28)$, $(11/4,7)$, shows that the vertical edge
of the Newton polygon is the $3m$-th power of $x^3y^8p(y)$ with $p$ of degree $4$. The element
$F$ of their Theorem~2.6 shows that $p$ has at most three distinct roots. A translation of $y$
by a root of multiplicity $2$, $3$ or $4$ then produces, respectively, a lower corner $(9,6)$ that their study of the lower side
excludes, a corner on the diagonal, which
their Theorem~2.6 forbids, or a standard pair with the chain $(9,36)$, $(9,12)$, which is absent
from the list (this last case relies on the computer enumeration of that list). All
statements are proved relative to the cited results; an ancillary script checks the
arithmetic. Nothing in this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$,
$L^{(l)}=K[x^{\pm1/l},y]$ and $[P,Q]=P_xQ_y-P_yQ_x$. We use the notation of \cite{GGV1}: for
a weight $(\rho,\sigma)$, $v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the
leading form, $\st_{\rho,\sigma}$ and $\en_{\rho,\sigma}$ its end points; for points $A,B$ of
the plane, $A\sim B$ means that $A$ and $B$ are aligned with the origin
\cite[Definition 1.14]{GGV1}. \emph{Standard $(m,n)$-pairs} and \emph{regular corners} are defined in
\cite[Definitions 4.3, 5.5]{GGV1}, \emph{complete chains} in \cite[Definition 2.19]{GGV4} and
\emph{possible last lower corners} in \cite[Definition 3.17]{GGV2}.

\begin{hypothesis}\label{data}
$(m,n)=(2,3)$ and $(P,Q)$ is a standard $(m,n)$-pair in $L$ with $[P,Q]\in K^\times$,
$\deg P=45m$, $\deg Q=45n$, which is a minimal pair and satisfies
$(-1,1)<\operatorname{Succ}_P(1,0),\operatorname{Succ}_Q(1,0)<(-1,0)$, as in
\cite[Corollary 5.21(2),(4)]{GGV1}, and whose complete chain given by
\cite[Theorem 2.20]{GGV4} is
\[
(9,36),\ (9,24),\ (11/3,8).
\]
\end{hypothesis}
This is the shape of degrees $(90,135)$ of \cite[Section 6]{GGV4} with these three corners.

\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}.
\end{theorem}

\begin{remark}\label{prior}
For the chain $(8,32)$, $(8,28)$, $(11/4,7)$ the four authors prove in \cite{GGHV22} that a
translation of $y$ produces the corner $(8,4)$, impossible by \cite[Proposition 3.29]{GGV2};
this case, the case $B_0=(8,28)$, $B_1=(8,40)$ (which we read as the chain $(8,40)$,
$(8,28)$, $(11/4,7)$) and the case $B_0=(9,21)$, $B_1=(9,27)$, which leads to the corner
$(9,6)$, are stated without a written proof in \cite[Remark 3.31]{GGV2}. The present note applies the
first part of that argument (Lemma~\ref{top} below) and adds Lemma~\ref{roots}. We found no
exclusion of the shape of Standing data~\ref{data} in the literature we searched; its novelty
is not otherwise verified. The preprint \cite{GGHV17} of the four authors discards all cases
with $\max\{\deg P,\deg Q\}\le150$ except $(75,125)$, using a formula for the intersection
number of a Jacobian pair; in the later version of that work \cite{GGHV19} only an inequality
is obtained, and the authors state that the infinite families cannot be discarded in this
way. They treat in \cite{GGHV22} the shapes of degree below $125$ and obtain the bound $108$.
\end{remark}

\section{The vertical edge}
\begin{lemma}\label{top}
There are $\lambda\in K^\times$ and $p\in K[y]$ of degree $4$ with $p(0)\ne0$ such that
\[
\ell_{1,0}(P)=\lambda\,x^{9m}\bigl(y^8p(y)\bigr)^{3m}.
\]
\end{lemma}
\begin{proof}
Let $\bigl((P_i,Q_i),(A_i,A_i'),(\rho_i,\sigma_i),l_i\bigr)$ be the data of
\cite[Theorem 2.20]{GGV4}, with $A_0=(9,36)$, $A_1=(9,24)$, $A_2=(11/3,8)$. By item (5) there (with $h=0$, $i=1$) and \cite[Definition 5.5]{GGV1},
$A_0=\frac1m\en_{\rho_0,\sigma_0}(P_1)$ and $A_1=\frac1m\st_{\rho_0,\sigma_0}(P_1)$ are the
end points of $\ell_{\rho_0,\sigma_0}(P_1)$; thus $v_{\rho_0,\sigma_0}(A_0)=v_{\rho_0,\sigma_0}(A_1)$
with $A_0\ne A_1$ on a vertical line, so $\sigma_0=0$, and $(\rho_0,\sigma_0)=(1,0)$ since
$(\rho_0,\sigma_0)\in\,](1,-1),(1,0)]$. As $(P,Q)$ is standard,
$v_{1,-1}(\st_{1,0}(P))<0$, so the type II corner $(A_0,(1,0))$ of $(P,Q)$ is of type II.a)
(see the classification that follows \cite[Remark 5.8]{GGV1}); by
\cite[Theorem 2.20(7)]{GGV4}, $(P_1,Q_1)=(P,Q)$ and $A_1=\frac1m\st_{1,0}(P)$. Hence
$\ell_{1,0}(P)=\lambda x^{9m}H(y)$ with $\lambda\in K^\times$, $H\in K[y]$ monic,
$\operatorname{ord}_0H=24m$ and $\deg H=36m$. By item (5) (with $h=1$, $i=2$), $A_1$ and $A_2$ are the end points of
$\ell_{\rho_1,\sigma_1}(P_2)$, and
$v_{3,-1}(A_1)=27-24=3=11-8=v_{3,-1}(A_2)$, so $(\rho_1,\sigma_1)=(3,-1)$. By items (4), (5)
and (9) of \cite[Theorem 2.20]{GGV4}, $(A_0,(1,0))$ and $(A_1,(3,-1))$ are regular corners of
the $(m,n)$-pair $(P_2,Q_2)$ in $L^{(l_2)}$, $\ell_{1,0}(P_2)=\ell_{1,0}(P)$, and
$(A_2,(\rho_2,\sigma_2))$ is a regular corner of type I with $(\rho_2,\sigma_2)<(3,-1)$.
In the increasing order of directions used in \cite[Theorem 7.6]{GGV1}, the corner
$(A_1,(3,-1))$ therefore has an index $j>0$ (the corner $(A_2,(\rho_2,\sigma_2))$ precedes it)
and $(A_0,(1,0))$ an index $i>j$. By \cite[Theorem 7.6(3)]{GGV1} the element $F_j$ of
\cite[Theorem 2.6]{GGV1} for the direction $(3,-1)$ satisfies
$\en_{3,-1}(F_j)=\frac{p_j}{q_j}A_1$ with $p_j,q_j$ coprime, and $v_{3,-1}(F_j)=3-1=2$. Since
$v_{3,-1}(A_1)=3$, we get $\frac{p_j}{q_j}=\frac23$, hence $q_j=3$. By
\cite[Theorem 7.6(2),(5)]{GGV1}, $\ell_{1,0}(P)=R^{md}$ for some $(1,0)$-homogeneous
$R\in L^{(l_2)}$ and some $d\in\mathbb N$ with $3\mid d$. Writing $R=\mu x^{e}r(y)$ with
$r\in K[y]$, we get $H=\nu\,r^{md}$ with $\nu\in K^\times$, so $H$ is the $(3m)$-th power of a
polynomial $h=y^8p$ with $\deg h=12$; adjusting $\lambda$ we may take $h$, hence $p$, monic.
\end{proof}

\section{The element $F$ of the vertical edge}
\begin{lemma}\label{roots}
The polynomial $p$ of Lemma~\ref{top} has at most three distinct roots.
\end{lemma}
\begin{proof}
We have $(1,0)\in\mathfrak V_{>0}$ and $v_{1,0}(P)=9m>0$. By \cite[Theorem 2.6]{GGV1}, with
statement (1) there, there is a $(1,0)$-homogeneous $F\in L$ with $v_{1,0}(F)=1$ and
$[F,\ell_{1,0}(P)]=\ell_{1,0}(P)$. Thus $F=xf(y)$ with $f\in K[y]$, and, with $H=h^{3m}$,
\[
[xf,x^{9m}H]=x^{9m}\bigl(fH'-9m\,f'H\bigr)=x^{9m}H,\qquad\text{that is}\qquad
f\,\frac{H'}{H}-9m\,f'=1 .
\]
Let $c$ be a root of $H$ of multiplicity $k\ge1$; write $H=(y-c)^kU$ with $U(c)\ne0$ and
$f=(y-c)^jV$ with $V(c)\ne0$, $j\ge0$. Then $fH'/H=(y-c)^{j-1}V\bigl(k+(y-c)U'/U\bigr)$. If
$j=0$, this has a pole at $c$ while $f'$ and $1$ are regular there, a contradiction. If $j\ge2$,
both $fH'/H$ and $f'$ vanish at $c$, while the right hand side is $1$, again a contradiction.
Hence $f$ has a simple root at every root of $H$, and $\deg f$ is at least the number of
distinct roots of $H=(y^8p)^{3m}$, which is $1+s$, where $s$ is the number of distinct roots of
$p$ (recall $p(0)\ne0$).

By \cite[Theorem 2.6(3)]{GGV1}, $\en_{1,0}(F)\sim\en_{1,0}(P)$ or $\en_{1,0}(F)=(1,1)$. Here
$\en_{1,0}(F)=(1,\deg f)$ and $\en_{1,0}(P)=(9m,36m)$, so $\deg f\in\{4,1\}$. Since $p$ is not
constant, $s\ge1$, so $\deg f\ge2$; hence $\deg f=4$ and $s\le3$.
\end{proof}

\section{Translations}
\begin{lemma}\label{transl}
Let $c$ be a root of $p$ of multiplicity $k$, let $\varphi\in\operatorname{Aut}(L)$ be given
by $\varphi(x)=x$, $\varphi(y)=y+c$, and put $(\tilde P,\tilde Q):=(\varphi(P),\varphi(Q))$.
Then $[\tilde P,\tilde Q]=[P,Q]$, the pair $(\tilde P,\tilde Q)$ is an $(m,n)$-pair in $L$ with
$\en_{1,0}(\tilde P)=\en_{1,0}(P)$, $\deg\tilde P=\deg P$, $\deg\tilde Q=\deg Q$, and
\[
\ell_{1,0}(\tilde P)=\lambda\,x^{9m}\bigl((y+c)^8p(y+c)\bigr)^{3m},\qquad
\tfrac1m\st_{1,0}(\tilde P)=(9,3k).
\]
Moreover $\tilde P$ and $P$ have the same leading forms in all directions $(\rho,\sigma)$ with
$\sigma>0$, and likewise for $\tilde Q$ and $Q$; in particular
$\operatorname{Succ}_{\tilde P}(1,0)=\operatorname{Succ}_P(1,0)$,
$\operatorname{Succ}_{\tilde Q}(1,0)=\operatorname{Succ}_Q(1,0)$, and
$\gcd(\deg\tilde P,\deg\tilde Q)=\gcd(\deg P,\deg Q)$.
\end{lemma}
\begin{proof}
This is essentially \cite[Proposition 3.9]{GGV1} with $l=1$, $k=0$; we recall the argument.
$\varphi$ has Jacobian $1$, so $[\tilde P,\tilde Q]=[P,Q]$. For a weight $(\rho,\sigma)$ with
$\sigma\ge0$, $\varphi$ maps a monomial $x^iy^j$ to $x^iy^j$ plus terms of strictly smaller
$(\rho,\sigma)$-degree when $\sigma>0$, and of the same $(1,0)$-degree when $\sigma=0$; hence
$\ell_{\rho,\sigma}(\tilde P)=\ell_{\rho,\sigma}(P)$ for $\sigma>0$ and
$\ell_{1,0}(\tilde P)=\varphi(\ell_{1,0}(P))$. This gives the displayed formula, whose lowest
power of $y$ is $y^{3mk}$, so $\frac1m\st_{1,0}(\tilde P)=(9,3k)$; the highest one is unchanged.
The total degree is $v_{1,1}$, and $(1,1)$ has $\sigma>0$, so degrees are unchanged; the
conditions defining an $(m,n)$-pair \cite[Definition 4.3]{GGV1} only involve $[\cdot,\cdot]$,
$v_{1,1}$, $v_{1,0}$ and $\en_{1,0}$, which are preserved. The sets of directions of $P$ and $\tilde P$ (and of $Q$ and $\tilde Q$) agree on
$](1,0),(-1,0)[$, where $\sigma>0$; since $\operatorname{Succ}_P(1,0)$ and
$\operatorname{Succ}_Q(1,0)$ lie in this interval, they are also the successors of $(1,0)$ for
$\tilde P$ and $\tilde Q$.
\end{proof}

\begin{lemma}\label{mult}
No root of $p$ has multiplicity $2$, $3$ or $4$.
\end{lemma}
\begin{proof}
Let $c$, $k$ and $(\tilde P,\tilde Q)$ be as in Lemma~\ref{transl}.

$k=2$: then $\frac1m\st_{1,0}(\tilde P)=(9,6)$ lies below the main diagonal, so $m(9,6)$ is a
corner of $H(\tilde P)$ below the main diagonal. Since $(\tilde P,\tilde Q)$ is an $(m,n)$-pair
in $L$ (the setting of \cite[Section 2]{GGV2}), running along $H(\tilde P)$ counterclockwise
from its point $(t,0)$ as in \cite[Remark 3.20]{GGV2} up to this corner (the edges met before
it have directions in $](0,-1),(1,-1)[$ by \cite[Proposition 2.1]{GGV2}, so their corners lie
below the main diagonal) gives an admissible chain with end point $(9,6)$, so $(9,6)$ is a possible last lower corner
\cite[Definition 3.17]{GGV2}. But $(9,6)=3\,(3,2)$ is not a possible last lower corner by
\cite[Proposition 3.29]{GGV2} (with $\wp=3$, $n'=3$). This is the argument of \cite{GGHV22} for
the chain $(8,32)$, $(8,28)$, $(11/4,7)$.

$k=3$: then $\st_{1,0}(\tilde P)=m(9,9)\sim(1,1)$, while $(1,0)\in\mathfrak V_{>0}$,
$v_{1,0}(\tilde P)=9m>0$ and $[\tilde P,\tilde Q]\in K^\times$; this contradicts
\cite[Theorem 2.6(4)]{GGV1}.

$k=4$: then $p=(y-c)^4$ and $\frac1m\st_{1,0}(\tilde P)=(9,12)$, which lies above the main
diagonal, so $(\tilde P,\tilde Q)$ is a standard $(m,n)$-pair
\cite[Definition 4.3]{GGV1}; by Lemma~\ref{transl} it has the degrees $(90,135)$, it is a minimal pair, and it satisfies
the conditions of \cite[Corollary 5.21(4)]{GGV1}; so it satisfies Standing data~\ref{data}
except possibly for the chain. By \cite[Theorem 2.20]{GGV4} it has a complete
chain with $A_0=(9,36)$, and the corner $(A_0,(\rho_0,\sigma_0))$ is a regular corner of type II
with $\frac1m\en_{\rho_0,\sigma_0}(\tilde P)=(9,36)$; since for $(\rho,\sigma)<(1,0)$ in $](1,-1),(1,0)]$ the point
$\en_{\rho,\sigma}(\tilde P)$ is $\st_{1,0}(\tilde P)$ or lies below it
\cite[Proposition 3.7]{GGV1}, and $\ell_{1,0}(\tilde P)$ is not a monomial, we get
$(\rho_0,\sigma_0)=(1,0)$. In the notation (5.4) of \cite[Section 5]{GGV1},
$\ell_{1,0}(\tilde P)=\lambda x^{9m}\mathfrak p(y)$ with
$\mathfrak p(y)=y^{12m}(y+c)^{24m}$, which has two distinct factors, and
$v_{1,-1}(\st_{1,0}(\tilde P))=m(9-12)<0$; so this corner is of type II.a) in the
classification that follows \cite[Remark 5.8]{GGV1}, and by
\cite[Theorem 2.20(7)]{GGV4} $A_1=A_0'=\frac1m\st_{1,0}(\tilde P)=(9,12)$. But \cite[Section 6]{GGV4} lists the complete chains of the possible counterexamples with
$\max\{\deg P,\deg Q\}\le150$ (the cases with $m$ and $n$ exchanged being obtained by
swapping $m$ and $n$); those with first corner $(9,36)$ are $(9,36),(17/9,4)$, for
$(m,n)=(3,2)$ and $(2,3)$, and $(9,36),(9,24),(11/3,8)$, for $(m,n)=(2,3)$. None has second
corner $(9,12)$. This step relies on the completeness of the list of \cite[Section 6]{GGV4},
which is the output of the algorithm of that paper. As a cross-check, an independent
reimplementation of the algorithms of \cite[Sections 1--2]{GGV4} (ancillary file
\texttt{anc/ggv4\_chains\_check.py}) finds that the valid edge $((9,36),(9,12))$ starts no
complete chain, and recovers the published chains through $(9,24)$, $(8,28)$, $(12,33)$ and
$(12,30)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Lemma~\ref{top}, $p$ has degree $4$; by Lemma~\ref{roots}, it has at most three distinct
roots. The multiplicities of its roots therefore form a partition of $4$ into at most three
parts, that is $(4)$, $(3,1)$, $(2,2)$ or $(2,1,1)$. Each of them has a part equal to $2$, $3$
or $4$, which Lemma~\ref{mult} excludes.
\end{proof}

\begin{remark}
The same method applied to the chain $(12,36)$, $(12,33)$, $(11/3,8)$ of degree $144$ gives
$\ell_{1,0}(P)=\lambda\bigl(x^4y^{11}(y-c)\bigr)^{3m}$ and, after translation, the last lower
corner $(12,3)$, which is a possible last lower corner; it does not settle that chain.
\end{remark}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} Theorem~\ref{main}, from
\cite[Theorems 2.6, 7.6, Definitions 1.14, 4.3, 5.5, the classification following
Remark 5.8, Propositions 3.7, 3.9]{GGV1},
\cite[Proposition 2.1, Remark 3.20, Definition 3.17, Proposition 3.29]{GGV2} and
\cite[Theorem 2.20 and the list of Section 6]{GGV4}. The case $k=4$ of Lemma~\ref{mult} relies
on the completeness of that list, which is the output of a computer enumeration in
\cite{GGV4}. The standing data are those of the standard pairs attached to a minimal
counterexample in \cite[Corollary 5.21]{GGV1}; the theorem is stated under them.
\item \textbf{Verified by exact computation} (ancillary file \texttt{anc/verify\_936.py}): the
value $q_j=3$, the classification of the points $(9,3k)$, the partitions, a transcription
of the rows of \cite[Section 6]{GGV4} used in Lemma~\ref{mult} (this checks the transcription,
not the completeness of the list), and, as a control on examples, the conclusion of
Lemma~\ref{roots}. The ancillary file \texttt{anc/ggv4\_chains\_check.py} gives the
cross-check described at the end of the proof of Lemma~\ref{mult}; it is not used in the
proof.
\item \textbf{Not claimed:} anything about the other shapes of the list, about the conjecture
itself, or a new bound on the degree of a counterexample.
\item Nothing in this note has been checked by a third party; it has not been validated by
professionals.
\end{itemize}


\begin{thebibliography}{99}
\bibitem{GGV1} C.~Valqui, J.~A.~Guccione, J.~J.~Guccione, \emph{On the shape of possible
counterexamples to the Jacobian Conjecture}, J. Algebra \textbf{471} (2017), 13--74,
\href{https://doi.org/10.1016/j.jalgebra.2016.08.039}{doi:10.1016/j.jalgebra.2016.08.039};
arXiv:1401.1784v3. Author order as in the journal; statement numbers refer to the arXiv
version v3.
\bibitem{GGV2} J.~A.~Guccione, J.~J.~Guccione, C.~Valqui, \emph{The two-dimensional Jacobian
conjecture and the lower side of the Newton polygon}, arXiv:1605.09430v2.
\bibitem{GGV4} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{Some algorithms
related to the Jacobian Conjecture}, arXiv:1708.07936v1.
\bibitem{GGHV17} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{The Jacobian
Conjecture: discarding infinite families using intersection numbers}, arXiv:1708.09367v1 (2017).
\bibitem{GGHV19} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{The Jacobian
conjecture: approximate roots and intersection numbers}, Pro Mathematica \textbf{30} (2019),
no.~60, 51--89.
\bibitem{GGHV22} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{Increasing the
degree of a possible counterexample to the Jacobian Conjecture from 100 to 108},
arXiv:2204.14178.
\end{thebibliography}
\end{document}